\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp trace bounds for column selection and two-spike spectra},pdfauthor={David LaPierre},pdfsubject={Numerical linear algebra}}
\makeatletter
\def\ps@articlehead{%
 \def\@oddhead{\small\itshape Trace bounds for column selection\hfil\normalfont\small David LaPierre}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\title{\vspace{-1.5em}Sharp trace bounds for column selection\\and two-spike spectra}
\author{David LaPierre\\[-2pt]\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Suppose a selector sees an entire positive semidefinite matrix and keeps the best $r+s$ columns, omitting $t$ columns. We measure the trace of the Nyström residual relative to the spectral tail after rank $r$. Over complex inputs the worst-case ratio approaches the volume bound $t(r+s+1)/((s+t)(s+1))$ in relative error as $s$ tends to infinity, uniformly over all positive $r,t$. A Gaussian construction works simultaneously for every subset, and an extension in the inverse matrix removes the restrictions on aspect ratios. For two columns and spectrum $(1+c,1+c,1,\ldots,1)$ we also bound the worst orientation at every $c>0$. Equality in the upper bound holds exactly in dimensions divisible by three over the reals or by four over the complex numbers. The sharp asymptotic lower ratios to the volume average are $7/9$ and $5/6$, respectively.
\end{abstract}

\section{Two questions about the volume bound}

If the columns of a data matrix are expensive to store, one may keep
a small subset and project all the others onto their span. How much
can even the best possible choice lose? A standard way to bound this
loss is to average over sets with probabilities proportional to
squared volumes. An average may be much larger than the best error.
We study when the two quantities can be close, first allowing the
spectrum to vary and then prescribing it.

Let $r,t\ge1$ and $s\ge0$ be integers. Write $k=r+s$ and $n=k+t$.
For an $n\times n$ complex Hermitian positive semidefinite matrix $A$,
set
\[
 \tau_r(A)=\sum_{j>r}\lambda_j(A),\qquad
 X_S(A)=\tr\big(A-A_{:S}(A_{SS})^\dagger A_{S:}\big).
\]
The eigenvalues are in decreasing order and the dagger denotes the
Moore--Penrose inverse. We use the full span of the selected columns,
with no subsequent rank truncation. Define
\begin{equation}\label{WU}
 W(r,s,t)=\sup_{\substack{A\succeq0\\\tau_r(A)>0}}
 \frac{\min_{|S|=k}X_S(A)}{\tau_r(A)},\qquad
 U(r,s,t)=\frac{t}{s+t}\left(1+\frac r{s+1}\right).
\end{equation}

\begin{theorem}[Uniform sharpness]\label{uniform}
For every $r,s,t$ as above,
\[
 \frac{tn}{(s+t)^2}\le W(r,s,t)\le U(r,s,t).
\]
The upper bound is exact as a supremum if $r=1$, $s=0$ or $t=1$.
Moreover
\begin{equation}\label{limit}
 \lim_{s\to\infty}\ \inf_{r,t\ge1}\frac{W(r,s,t)}{U(r,s,t)}=1 .
\end{equation}
\end{theorem}

The excess $s$ can grow arbitrarily slowly compared with either $r$
or $t$. The statement is multiplicative even when $U$ tends to zero.
In particular, if $k/r\to d>1$ with $r\to\infty$ and $k/n\to0$,
the sharp limiting error ratio is $1+1/(d-1)$.

\begin{corollary}[Optimal column count]\label{count}
Let $B(r,\eps)$ be the least integer such that for every $n\ge r$
and every such matrix, a selection of at most $B(r,\eps)$ columns
gives $X_S(A)\le(1+\eps)\tau_r(A)$. For every fixed $\eps>0$,
\[
 B(r,\eps)\le r+\ceil{r/\eps}-1,\qquad
 \lim_{r\to\infty} B(r,\eps)/r=1+1/\eps .
\]
\end{corollary}

Thus at tolerance $0.1$ the limiting requirement is eleven columns
per unit of target rank. At rank 100 the finite upper bound is 1,099.
The limit alone does not give a matching finite lower bound.
The companion paper \cite{pivot} analyzes a particular sequential
algorithm. Its obstruction to a smaller leading budget uses the
proportional-dimension case of our simultaneous lower construction.

\paragraph{Earlier estimates.}
Guruswami and Sinop \cite[Theorem 1.1]{gs} give the dimension-free
factor $(k+1)/(k-r+1)$ for column reconstruction. We regard the
finite upper estimate in \eqref{WU} as a consequence of standard
volume identities. The main question here is sharpness. In our
notation the block example in \cite[Lemma 6.2]{gs} gives the factor
$t/(s+t)$ times $1+r/k$ up to lower-order terms. See also
Osinsky \cite[Theorem 4, (23)]{osi}. At $k=2r$ and $n/r\to\infty$
the earlier lower expression tends to $3/2$, while \eqref{limit}
gives $2$.

Osinsky \cite[Theorem 3, (19)--(21)]{osi} gave the reduction from
a pseudoinverse lower bound using an identity perturbation.
We use this reduction. Related upper bounds for subset selection
appear in Kozyrev and Osinsky \cite[(2)]{ko}. The difficulty in a
lower bound is to force a large error for \emph{every} subset on
one input. Section~\ref{gaussian} does so with a fixed-degree term
of a random determinant. Section~\ref{lift} then raises the rank
without having to repeat the probabilistic estimate.

\paragraph{A prescribed spectrum.}
Write $e_j$ for the elementary symmetric sum of order $j$ of the
eigenvalues. For fixed positive eigenvalues the volume average
$(k+1)e_{k+1}/e_k$ is independent of orientation. Problem 4.7 of
Amsel et al.\ \cite[(15)--(16)]{workshop} asks about the largest
possible minimum error relative to this benchmark over real
orthogonal orientations. We treat $k=2$ with two equal spikes and
give the complex analogue. Our result in Section~\ref{pair} uses
Nesterenko's second-moment inequality \cite[Lemma 1]{nestC}
and Osinsky's repeated real example \cite[Lemma 2 and Proposition 2]{osi}.
In the large-dimension, large-spike limit specified below, the
ratio stays strictly below one.

\section{The finite estimates}\label{finite}

\subsection{Projection and inverse compression}

Factor $A=F^*F$ and let $F_S$ be the selected columns. For the
orthogonal projector $P_S$ onto their span,
\[
 P_S=F_S(F_S^*F_S)^\dagger F_S^*,\qquad
 X_S(A)=\norm{(I-P_S)F}_F^2=\min_C\norm{F-F_SC}_F^2 .
\]
Indeed an SVD of $F_S$ shows that the first formula retains exactly
the left singular vectors for positive singular values. Columnwise
orthogonal projection attains the minimum. In particular $X_S$
decreases weakly on adding indices. If $\rank A\le k$, some choice
of $k$ columns spans all columns of $F$.

Positive definite matrices suffice for the supremum in \eqref{WU}.
To see this, replace $A$ by $A+\eta I$ and let $\eta$ decrease to
zero. Given $S$ and its complement $T$, the block $A_{TS}$ vanishes
on $\ker A_{SS}$ by the Gram representation. In the Schur complement
on $T$, the inverse $(A_{SS}+\eta I)^{-1}$ therefore contributes
only on the positive eigenspaces of $A_{SS}$, where it converges to
the pseudoinverse. The minimum over finitely many $S$ converges and
so does the positive denominator. For $A\succ0$, block inversion
gives the useful identity
\begin{equation}\label{precision}
 X_S(A)=\tr\left(((A^{-1})_{TT})^{-1}\right).
\end{equation}

\subsection{The volume average}

For $\rank A\ge k$, choose $S$ with probability $\det A_{SS}/e_k$.
For each positive-weight set, multiplying the residual trace by
$\det A_{SS}$ gives the sum of the principal minors obtained by
adding one index, by the Schur determinant formula. For a singular
set these extensions all have zero determinant. Each $(k+1)$-set
occurs $k+1$ times. Consequently
\begin{equation}\label{average}
 \min_{|S|=k}X_S(A)\le\E X_S(A)=\frac{(k+1)e_{k+1}}{e_k}.
\end{equation}
Write $e_k^{(j)}$ for the sum omitting $\lambda_j$.
Every monomial in $e_{k+1}$ contains at least $s+1$ indices beyond
$r$. Hence
\[
 (s+1)e_{k+1}
 \le\sum_{j>r}\lambda_j e_k^{(j)}
 \le \frac{\tau_r(A)}{s+t}\sum_{j>r}e_k^{(j)}
 \le\frac{\tau_r(A)t}{s+t}e_k .
\]
For the middle step the sequences are oppositely ordered, since
$e_k^{(j)}-e_k^{(i)}=(\lambda_i-\lambda_j)e_{k-1}^{(i,j)}$.
For the last step include all $j$ and count each monomial $t$ times.
Together with the exact low-rank case this proves the upper bound,
including the undivided inequality for zero tail.

\subsection{A constant diagonal}

Put $h=s+t$. Take a rank-$h$ projection $P$ with diagonal $h/n$,
for example the projection onto $h$ columns of the unitary discrete
Fourier matrix. For $z>0$ use $A=(P+zI)^{-1}$. Its tail equals
$h/(1+z)$. For any $t$ omitted indices, the arithmetic-harmonic
mean inequality in \eqref{precision} gives
\[
 X_S(A)\ge\frac{t^2}{\tr(P_{TT}+zI_t)}=\frac{t}{h/n+z}.
\]
Let $z\downarrow0$. This proves the first inequality in the theorem
and yields
\begin{equation}\label{edges}
 \frac WU\ge\frac{n(s+1)}{(s+t)(r+s+1)}
 =1-\frac{r(t-1)}{(s+t)(r+s+1)} .
\end{equation}
It gives equality for $t=1$. If $s=0$, take this one-omission example
and append $t-1$ zero rows and columns. The best error stays the same
since one can replace a selected zero column by any unused original
column. The tail and $U=r+1$ are unchanged.

For $r=1$ choose $P=I-\mathbf1\mathbf1^*/n$. The eigenvalues of
$P_{TT}$ are $1$ with multiplicity $t-1$ and $k/n$ once. Thus
$X_S(A)\to t-1+n/k=t(k+1)/k$ for every $S$, giving equality after
division by $h$.

\section{A simultaneous example for comparable dimensions}\label{gaussian}

\begin{lemma}\label{sim}
Suppose that $r,s,t$ tend to infinity and the ratios $r/s$ and
$t/s$ stay in a compact subinterval of $(0,\infty)$. Fix
$0<\eta<1$. For every sufficiently large triple there is an
$n\times r$ complex matrix $H$ such that, for \emph{all} row sets
$S$ of size $k$, writing $Y=H_{S:}$ and $Z=H_{S^c:}$, we have
\begin{equation}\label{common}
 G=Y^*Y\succ0,\qquad
 \tr(ZG^{-1}Z^*)\ge (1-\eta)\frac{rt}{s+1}.
\end{equation}
\end{lemma}

\begin{proof}
Give $H$ independent entries of density $\pi^{-1}\exp(-|z|^2)$
on $\C$. All required column ranks for each $Y$ hold almost surely,
since a nonzero polynomial vanishes with probability zero. We work
with one fixed $S$ until the last step. Given $Y$, the omitted rows
remain independent standard circular Gaussian vectors. For any
$\theta>0$, diagonalization and scalar Gaussian integration give
\begin{equation}\label{laplace}
 \E\left[e^{-\theta\tr(ZG^{-1}Z^*)}\mid Y\right]
 =\det(I+\theta G^{-1})^{-t}.
\end{equation}
We will obtain a lower bound for this determinant from just one
degree $q$, chosen independently of $r,s,t$.

Put $u=\eta/16$ and choose $1\le q\le r$. For $J$ a set of $q$
columns write $X=Y_{:J}$. Project off the span of the remaining
columns by the orthogonal projection $P$. Block inversion gives
\[
 (G^{-1})_{JJ}=(X^*PX)^{-1},\qquad \rank P=s+q.
\]
Conditional on the remaining columns, $\tr(X^*PX)$ has the law of
a sum of $q(s+q)$ independent mean-one exponentials by unitary
invariance. In particular, for $a=u/4$,
\begin{align*}
 \Pr\{\tr(X^*PX)>(1+u)q(s+q)\}
 &\le \left(\frac{e^{-a(1+u)}}{1-a}\right)^{q(s+q)}
 \le e^{-a^2qs}.
\end{align*}
The last inequality follows from $-\log(1-a)\le a/(1-a)$.
By a union bound and arithmetic-geometric means, except with
probability $2^r e^{-a^2qs}$ or less, all these minors satisfy
$\det((G^{-1})_{JJ})\ge[(1+u)(s+q)]^{-q}$.

Set $\theta=qs/r$. On this event, positivity of the coefficients
in the determinant expansion gives
\[
 \det(I+\theta G^{-1})
 \ge\binom rq\left(\frac{qs}{r(1+u)(s+q)}\right)^q
 \ge\exp((1-5u)q).
\]
For the last inequality take $q$ large and fixed, then $r,s$
large. Indeed, the middle expression converges to
$q^q/(q!(1+u)^q)$, and integration of $\log x$ gives
$\log(q!)\le(q+1)\log q-q+1$.

By \eqref{laplace} and exponential Markov, the conditional probability
of a trace below \eqref{common} on this event is at most
\[
 \exp\{qt[(1-\eta)s/(s+1)-(1-5u)]\}\le e^{-uqt}.
\]
There are at most $2^n$ possible sets $S$. Since $n/s$ and $n/t$
are bounded, we can choose $q$ at the outset large enough that
\[
 2^n\left(2^r e^{-a^2qs}+e^{-uqt}\right)\to0 .
\]
This union bound needs no independence between the tests for
different selections. The resulting realization works for every $S$.
\end{proof}

\begin{proposition}\label{compact}
Under the dimensional hypotheses of Lemma~\ref{sim}, $W/U\to1$.
\end{proposition}
\begin{proof}
Apply the identity-perturbation construction of
\cite[Theorem 3]{osi} in Gram form. For $H$ from the lemma set
$A=I+\lambda HH^*$ with $\lambda>0$. Its tail is $s+t$.
The Schur complement on the omitted rows is
\[
 I_t+Z(G+\lambda^{-1}I_r)^{-1}Z^*,
\]
by the matrix inversion lemma. Take $\lambda\to\infty$ at fixed
dimensions. There are only finitely many choices, so
\[
 W\ge\frac{t}{s+t}\left(1+(1-\eta)\frac r{s+1}\right)
 \ge(1-\eta)U .
\]
The conclusion follows since $\eta$ is arbitrary.
\end{proof}

\section{Removing the dimensional restrictions}\label{lift}

The Gaussian proof uses many extra and omitted rows to pay for its
union bound. Increasing the number of omissions is easy by padding.
Increasing the rank while preserving a useful lower bound requires
a different operation. We repeat rows in a representation of the
\emph{inverse} and force a severe penalty for omitting duplicates.

\begin{lemma}[Extension of rank]\label{extend}
If $1\le r_0\le r$ and $1\le t_0\le t$, then
\[
 W(r,s,t)\ge \floor{\frac{r+s+t_0}{r_0+s+t_0}}W(r_0,s,t_0).
\]
\end{lemma}
\begin{proof}
Put $d=r_0+s+t_0$, $N=r+s+t_0$ and $m=\lfloor N/d\rfloor$.
First work in dimension $N$. Let $B$ be any $d\times d$ positive
definite matrix. Stack $m$ copies of $I_d/\sqrt m$ and append
$N-md$ zero rows to obtain an $N\times d$ isometry $V$. For
$L>\lambda_1(B)$ take
\[
 A_L=VBV^*+L(I-VV^*),\qquad
 A_L^{-1}=VB^{-1}V^*+L^{-1}(I-VV^*).
\]
We have added $N-d=r-r_0$ leading eigenvalues equal to $L$, so
$\tau_r(A_L)=\tau_{r_0}(B)$.

Consider any $t_0$ omitted indices $T$. If $T$ uses a zero row
of $V$ or two copies of the same row, there is a unit vector
in $\ker V_{T:}^*$. The compressed inverse has eigenvalue $1/L$
on that vector and the error in \eqref{precision} is at least $L$.
In the remaining case, $T$ corresponds to distinct original indices
$J$, and up to permutation
\[
 (A_L^{-1})_{TT}=\frac1m(B^{-1})_{JJ}+\frac{1-1/m}{L}I_{t_0}.
\]
Its inverse trace tends to $m$ times the error for $B$ omitting $J$.
Every $J$ occurs. Taking the minimum over these finitely many choices,
then the supremum over $B$, proves the assertion for $t=t_0$. The
reduction to positive definite inputs was justified in
Section~\ref{finite}. Append $t-t_0$ zero rows and columns to finish
as in the case $s=0$.
\end{proof}

\begin{proof}[Completion of \thmref{uniform}]
Consider any sequence with $s\to\infty$. It suffices to prove that
every subsequence has a further subsequence along which $W/U\to1$.
Extract limits of $r/s,t/s$ in $[0,\infty]$. If either is zero,
\eqref{edges} suffices. If both are positive and finite, use
Proposition~\ref{compact}.

In the remaining cases fix an integer $M\ge2$. When $r/s\to\infty$
take $r_0=M^2s$, and otherwise take $r_0=r$. When $t/s\to\infty$
take $t_0=Ms$, and otherwise take $t_0=t$. The inequalities in
Lemma~\ref{extend} hold eventually. In its notation,
\[
 \frac{W(r,s,t)}{U(r,s,t)}
 \ge \frac{W(r_0,s,t_0)}{U(r_0,s,t_0)}
     \frac{t_0/(s+t_0)}{t/(s+t)}
     \frac{m(r_0+s+1)}{r+s+1}.
\]
The first factor tends to one and the second is at least
$M/(M+1)$. The last is one if $r_0=r$. Otherwise $N/d\to\infty$,
so the floor costs a relative $o(1)$, and $N/(r+s+1)\to1$.
Writing $b_M=\lim t_0/s$, the last factor tends to
$(M^2+1)/(M^2+1+b_M)$. Here $b_M$ is fixed or equal to $M$.
Letting $M\to\infty$ gives the required lower limit. This argument
applies to any sequence of ranks and omissions, proving uniformity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{count}]
Use $s=\lceil r/\eps\rceil-1$. If $n\le r+s$ take every column.
Otherwise the finite estimate gives $U\le1+\eps$.

For the converse fix $0\le d<1+1/\eps$. Choose
$\max(0,d-1)<\alpha<1/\eps$, let $s=\lceil\alpha r\rceil$ and
take $t=r^2$. Then $U\to1+1/\alpha>1+\eps$. By \eqref{limit},
for every sufficiently large $r$ the supremum $W$ exceeds
$1+\eps$. Some positive definite input thus defeats all selections
of $r+s$ columns. By monotonicity, every selection of at most
$\lceil dr\rceil$ columns fails on this input. Let $d$ increase
to $1+1/\eps$.
\end{proof}

\section{Two selected columns and two equal spikes}\label{pair}

We now fix the spectrum. Let $n\ge4$, $c>0$ and
$A=I+cUU^*$, where $U$ has two orthonormal columns over
$\mathbb F=\R$ or $\C$. These are exactly the orthogonal or unitary
orientations of $(1+c,1+c,1,\ldots,1)$. In this section $U$ is a
frame matrix. Write
\[
 x_2=\max_U\min_{|S|=2} X_S(A),\qquad
 y_2=3e_3(A)/e_2(A).
\]
The maximum exists by compactness and continuity, since all
principal blocks are positive definite. By \eqref{average},
$x_2\le y_2$. The following bound uses the geometry of the rows.
Use $d=2$ over $\R$ and $d=3$ over $\C$. Put $p=d+1$, $a=1+1/d$
and $b=1/c$. Define
\[
 m=p\floor{n/p},\qquad
 Q(j)=\frac{2j+bj^2}{a+2bj+b^2j^2/2}.
\]

\begin{theorem}[Worst orientation]\label{worst}
For every $c>0$,
\begin{equation}\label{band}
 n-4+(1+b)Q(m)\le x_2\le n-4+(1+b)Q(n).
\end{equation}
Equality on the right holds if and only if $p$ divides $n$.
At equality the normalized traceless row projectors form a
regular simplex with equal multiplicities, and all rows have
squared norm $2/n$.
\end{theorem}

\begin{theorem}[Comparison with the volume average]\label{ratios}
For all $n\ge4$ and $c>0$,
\begin{equation}\label{floor}
 \frac{x_2}{y_2}\ge\frac{n-4+2m/a}{3(n-2)}.
\end{equation}
If $p\mid n$, this lower bound is the infimum over $c>0$.
In particular, the infimum is $(7n-12)/(9(n-2))$ for $3\mid n$
over $\R$ and $(5n-8)/(6(n-2))$ for $4\mid n$ over $\C$.
Along every sequence with $n\to\infty$ and $n/c\to0$,
\[
 \lim\frac{x_2}{y_2}=
 \begin{cases}7/9&(\mathbb F=\R),\\5/6&(\mathbb F=\C).\end{cases}
\]
These are the sharp asymptotic lower constants uniformly in $c>0$.
\end{theorem}

\subsection{The inverse trace and Nesterenko's second moment}

Set $G=U_{S:}^*U_{S:}$ for a pair $S$. The Schur complement on the
remaining rows equals $I+U_{S^c:}(G+bI)^{-1}U_{S^c:}^*$. Since
$U_{S^c:}^*U_{S^c:}=I-G$, we get
\begin{equation}\label{schur2}
 X_S=n-4+(1+b)\tr((G+bI)^{-1})
 =n-4+(1+b)\frac{\tr G+2b}{\det G+b\tr G+b^2}.
\end{equation}

For row $u_i$, put $r_i=\norm{u_i}^2$ and
$H_i=u_i^*u_i-r_iI/2$. The traceless symmetric or Hermitian matrices
form a real inner product space of dimension $d$ with inner product
$\langle H,K\rangle=\tr(HK)$. We have $\sum_i H_i=0$,
$\norm{H_i}_F^2=r_i^2/2$ and $\sum_i r_i=2$. For $S=\{i,j\}$
the squared row minor $\det G$ is
\[
 D_{ij}=\tfrac12r_i r_j-\langle H_i,H_j\rangle .
\]
This defines a real symmetric matrix with $D_{ii}=0$ and
$D\mathbf1=(r_i)_i$. Thus $D_{ij}$ for $i<j$ are probabilities.
Under these probabilities, $\E\tr G=\sum_i r_i^2=:T$.

We use Yuri Nesterenko's estimate \cite[proof of Lemma 1, (2.8)]{nestC}.
His matrix $P$ is $2D$ in complex dimension two. We recall his
compression argument, keeping $d$ explicit to include real frames.
The aim here is to average the denominator in \eqref{schur2}.
Nesterenko used the estimate for the inverse operator norm.

Compress $D$ to $\mathbf1^\perp$ and call the compression $C$.
For $v=\mathbf1/\sqrt n$, we have $v^\top Dv=2/n$ and
$\norm{Dv}^2=T/n$, so $\tr C=-2/n$. The Gram representation of $D$
shows that $C$ has at most $d$ negative eigenvalues. Their absolute
values sum to at least $2/n$, whence $\tr(C^2)\ge4/(dn^2)$.
Splitting off $v$ yields
\begin{equation}\label{nest}
 \E\det G=\sum_{i<j}D_{ij}^2
 =\tfrac12\tr(D^2)=T/n-2/n^2+\tfrac12\tr(C^2)
 \ge T/n-2(1-1/d)/n^2.
\end{equation}
For a ratio with positive denominator, some positive-weight pair
has ratio at most the ratio of the two averages. Thus
\[
 \min_{|S|=2}\tr((G+bI)^{-1})
 \le\frac{T+2b}{(b+1/n)T+b^2-2(1-1/d)/n^2}
 \le Q(n).
\]
Indeed $T\ge4/n$ and the fraction has positive denominator there.
Its derivative has the sign of $-b^2-2b/n-2(1-1/d)/n^2<0$.
This proves the upper bound in \eqref{band}.

\subsection{Equality and padding}

\begin{proof}[Completion of \thmref{worst}]
If the upper value is attained then $T=4/n$, so every $r_i=2/n$.
All pairs with $D_{ij}>0$ must have identical quotients in
\eqref{schur2}. Otherwise the smallest would be strictly less
than the ratio of the averages. Since the trace is fixed at $4/n$,
these determinants all equal $2a/n^2$.

Put $V_i=nH_i/\sqrt2$. These are unit vectors in the traceless
space with sum zero, and
$D_{ij}=2(1-\langle V_i,V_j\rangle)/n^2$.
Consequently any two distinct vectors have inner product $-1/d$.
If a vector occurs $l$ times, its inner product with the zero sum
gives $l-(n-l)/d=0$. Every multiplicity is $n/(d+1)$. This proves
the divisibility and identifies the simplex of directions.

Conversely take the $p$ unit vertices of a centered regular simplex
in the traceless space and repeat each $m/p$ times. Such vertices
are obtained by centering the coordinate vectors in $\R^p$ and
normalizing in the resulting hyperplane. For each vertex choose a
row $u_i$ with
\[
 u_i^*u_i=(I+\sqrt2 V_i)/m.
\]
This is possible because a unit traceless matrix in the space has
eigenvalues $\pm1/\sqrt2$. The outer products sum to $I$. Every
pair has trace $4/m$. Its determinant is $2a/m^2$ for distinct
vertices and zero otherwise. Thus the minimum inverse trace is
exactly $Q(m)$. For $m=n$ this attains the upper bound.

Append $n-m$ zero rows if necessary. A pair involving a zero has
determinant zero and trace at most $4/m$. For these pairs the
quotient $(z+2b)/(bz+b^2)$ is decreasing in the trace $z$, so it is
at least the value for two identical nonzero rows, and hence at
least $Q(m)$. This proves the lower bound for every $n$.
\end{proof}

\paragraph{Relation to earlier constructions.}
For real rows the three lines are Osinsky's repeated example
\cite[Lemma 2 and Proposition 2, pp.~2028--2029]{osi} up to
normalization and signs. In his construction the blocks
$[I_2\ \mathbf1]$ repeat. Any nonsingular pair represents the
third direction by coefficients of modulus one, giving squared
Frobenius norm $4m/3$ for the coefficient matrix. After whitening
the rows of the block matrix this is precisely the inverse trace
at $b=0$ on the nonsingular pairs. The complex lines correspond to
the tetrahedral configuration in \cite{nestC,renes}. For the real
inverse operator norm see Sengupta and Pautov \cite{sp},
Nesterenko \cite{nestR} and Sun \cite{sun}. Here the positive ridge
makes the inverse trace finite even at parallel pairs.

\subsection{A finite comparison at every spike size}

\begin{proof}[Proof of \thmref{ratios}]
Direct expansion on the given eigenvalue list gives
\[
 E=2e_2=2c^2+4(n-1)c+n(n-1),\qquad
 F=\frac{6e_3}{n-2}=6c^2+6(n-1)c+n(n-1).
\]
Thus $y_2=(n-2)F/E$. Put $D=2ac^2+4mc+m^2$. By \eqref{band},
\[
 x_2\ge n-4+\frac{2(c+1)(2mc+m^2)}{D}.
\]
After clearing positive denominators, it suffices to show
\begin{equation}\label{poly}
 3E\big[a(n-4)D+2a(c+1)(2mc+m^2)\big]
 -[a(n-4)+2m]FD\ge0 .
\end{equation}
Here is a short factorization. Call the left side $\Delta(n)$,
keeping $m$ fixed. Put
\[
 B=D-a(c+1)(2c+m)=((4-a)m-2a)c+m(m-a)>0 .
\]
Since $3E-F=2(n-1)(3c+n)$, we have
\[
 \frac{\Delta(n)}{2(n-1)(3c+n)}
 =[a(n-4)+2m]D
 -3mB\left(1+\frac{c}{3c+n}+\frac{2c^2}{(n-1)(3c+n)}\right).
\]
The right side increases with $n$. It suffices to evaluate it at
$n=m$, including the algebraic endpoint $m=3$. Direct expansion gives
\begin{align*}
 (p-1)^2\Delta(m)=(m-p)\big[&
 2(p-1)m^2(m-1)(m+10c)\\
 &+m A_p(m)c^2+C_p(m)c^3\big],
\end{align*}
where
\[
\begin{array}{c|rr}
 p&A_p(m)&C_p(m)\\\hline
 3&132m-144&132m-144\\
 4&196m-208&192m-192
\end{array}
\]
All terms are nonnegative for $m\ge p$, proving \eqref{floor}.

When $p\mid n$, \eqref{band} gives the exact value. Taking
$c\to\infty$ at fixed $n$ makes its quotient by $y_2$ tend to
$(n-4+2n/a)/(3(n-2))$, as claimed. For unrestricted $n\to\infty$,
$m/n\to1$ and \eqref{floor} gives a uniform lower limit of
$(1+2/a)/3$. If also $n/c\to0$, then $Q(m)/n,Q(n)/n\to2/a$ and
$F/E\to3$. Both sides of \eqref{band} therefore give the stated
limits.
\end{proof}

\section{The exceptional real case in dimension four}\label{four}

The divisibility test gives a strict inequality in the real case
$n=4$. Here the three complementary pairs of minors determine the
answer for every positive $c$.

\begin{proposition}\label{fourprop}
Let $n=4$ over $\R$ and let $u$ be the unique root in $[1/3,1/2]$ of
\[
 3u-1+(2u-1)\beta(u)=0,\qquad
 \beta(u)=\frac{2+2c+c^2(1-u)}{c(2+c)}.
\]
Then
\[
 x_2=\frac{(1+c)(2+c)}{1+c+c^2u/2}.
\]
In particular at $(2,2,1,1)$,
$x_2=(9+\sqrt{21})/5<36/13=y_2$.
\end{proposition}

\begin{proof}
The function $\beta$ is positive and decreasing on this interval.
The left side of the equation increases strictly from a negative
to a positive value. Denote the proposed error by $L$.

Write $\Delta_{ij}$ for the signed row minors of $U$ and
$d_{ij}=\Delta_{ij}^2$. By Cauchy--Binet the six squares sum to one.
Group complementary pairs as $(12,34),(13,24),(14,23)$.
Let $w_l$ be the sum and $z_l$ the first minus the second square
in group $l$. For the first pair in each group,
$\det G=(w_l+z_l)/2$ and $\det(I-G)=(w_l-z_l)/2$, so
$\tr G=1+z_l$. The opposite pair replaces $z_l$ by $-z_l$.
Equation~\eqref{schur2} becomes
\[
 \frac{(1+c)(2+c\pm c z_l)}
      {1+c+c^2w_l/2\pm(c+c^2/2)z_l}.
\]
The lesser of these errors is at most $L$ exactly when
$w_l+\beta(u)|z_l|\ge u$.

Suppose all three groups violate this inequality. Then
$\sum_l |z_l|<(3u-1)/\beta(u)$.
By the real Pl\"ucker relation
$\Delta_{12}\Delta_{34}-\Delta_{13}\Delta_{24}
 +\Delta_{14}\Delta_{23}=0$,
the largest of the three numbers $\sqrt{w_l^2-z_l^2}$ equals
the sum of the other two. Each number is at most $w_l<u$.
Their sum is therefore less than $2u$. On the other hand it is
at least $\sum_l(w_l-|z_l|)>1-(3u-1)/\beta(u)=2u$.
This contradiction proves the upper bound.

For the reverse inequality take the orthonormal columns
\[
 (1/\sqrt2,0,0,-1/\sqrt2)^\top,\qquad
 (\sqrt{1/2-u},\sqrt u,\sqrt u,\sqrt{1/2-u})^\top .
\]
The three groups of squares are $(u/2,u/2)$, $(u/2,u/2)$ and
$(1-2u,0)$. In every group $w_l+\beta(u)|z_l|=u$ by the root
equation, so the smallest error is $L$. At $c=1$ the root is
$5-\sqrt{21}$, which gives the displayed comparison.
\end{proof}

\section*{Scope and verification}

The uniform limit leaves open the general behavior for fixed
positive excess when rank and omissions both grow. For a prescribed
spectrum the two-spike calculation uses two rows in an essential
way. It leaves the general question of \cite{workshop} open.

The Lean 4.37.1 development
\href{https://github.com/Hatsuwr/column-selection-trace-bounds/releases/tag/v1.0.0}{\texttt{BestColumns} (v1.0.0)} verifies
the main results. In particular,
\texttt{RPC.Application.nystrom\_uniform} and
\texttt{RPC.Application.best\_limit} concern the actual pseudoinverse
residual. The formal proof of uniformity uses a quantitative
reduction in place of the subsequence argument. The two-column
proofs in \texttt{RPC.TwoSpikes} use a weighted averaging argument
in place of the compression proof of \eqref{nest}. They include
the divisibility criteria, both infima and the limiting ratios.
The formal polynomial comparison expands in $m-p,n-m,c$. The
factorization above is a shorter written proof. The dimension-four
formula is verified in \texttt{RPC.Plane.real\_four}.

\clearpage
\subsection*{Contributions}
David LaPierre directed the research and supplied the full text of
\cite{osi}. AI systems developed and checked the mathematics.
Codex developed the finite-aspect calculation, rank extension,
real averaging argument, dimension-four calculation and finite
ratio estimates, wrote the manuscript and formalized the results.
Dot 3 proposed the simultaneous lower example and identified the
divisibility criterion and limiting ratios. Dot 2 checked the rank
extension and suggested a Gaussian argument in batches. Dot 1 and
Dot 2 separately suggested the complex extension. Dot 1 and Dot 3
also suggested variants of the determinant argument. The Dot labels
are pseudonyms for AI agents. No complete, independent human
verification is claimed.

\end{document}